\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\setlist{nosep}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Nonopen flat and formally smooth loci,\\
after Hochster and Grothendieck\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}\\[0.6em]
\large Cohomology and motives IV: schemes, VIII}
\author{}
\date{30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck's Montpellier notes ask whether the flat locus of a
homomorphism of Noetherian rings is open, and whether a flat
homomorphism has an open locus of formally smooth local fibres.
Hochster's one-dimensional domain with infinitely many cusps gives
negative answers to both unrestricted questions. We identify both
loci exactly: each consists only of the generic point, and neither
contains a nonempty open subset. A square-zero lifting test and a
Frobenius relation make the two local obstructions explicit, including
characteristics two and three. Frobenius also gives an inclusion of
Noetherian domains with field generic fibre and no nonempty flat open.
The construction is known; we give the scalar-descent step from the
algebraically closed formulation of Hochster's theorem and distinguish
the established finite-presentation repairs from the notes' undefined
qualification on good rings.
\end{abstract}

\section{Two openness questions}

This eighth paper of \emph{Cohomology and motives IV: schemes}
treats openness questions in Grothendieck's notes on local algebra.
In cote~22, scan~020, question~3, Grothendieck considers a flat map
$A\to B$ of Noetherian rings and asks whether the points whose
local fibre rings are formally smooth over the corresponding residue
fields form an open set. Scan~021 continues the discussion with a
qualification about \emph{bons anneaux}, a localization question,
and a suggested relation with resolution of singularities.
Question~4 on scan~021 separately asks whether an arbitrary map of
Noetherian rings has an open flat locus \citep{Grothendieck22}.
The two questions concern different maps in the example below.

We use \emph{formal smoothness} for the property called formally
simple in these notes. A local $k$-algebra $(T,\mathfrak n)$ is
formally smooth for its maximal-ideal topology if every continuous
$k$-algebra map $T\to C/K$, for a discrete algebra $C$ and $K^2=0$,
has a continuous lift to $C$. Discrete formal smoothness tests every
algebra map, without a continuity restriction. No finite-presentation
hypothesis is part of either definition.

For a ring map $A\to B$, its \emph{flat locus} is the subset of
$\Spec B$ consisting of the primes $\mathfrak q$ for which
$B_{\mathfrak q}$ is flat over $A_{\mathfrak p}$, where
$\mathfrak p$ is the inverse image of $\mathfrak q$. This is
equivalent to flatness over $A$ \citep[Tag~00HT]{Stacks}.
The generic point of the spectrum of a domain is the zero prime.

For any field $k$, choose algebraically independent elements
$z_1,z_2,\ldots$ and put
\begin{equation}\label{eq-cusp-construction}
 \begin{split}
 D_k&=k[z_i^2,z_i^3\mid i\geq1]\subset k[z_i\mid i\geq1],\\
 P_{i,k}&=(z_i^2,z_i^3)D_k,\qquad
 S_k=D_k\setminus\bigcup_{i\geq1}P_{i,k},\qquad
 R_k=S_k^{-1}D_k.
 \end{split}
\end{equation}
Each $P_{i,k}$ is prime: its quotient is the same monomial algebra
in the variables other than $z_i$. Thus $S_k$ is multiplicatively
closed. The construction is Hochster's. Its Noetherianity, despite
the infinitely many variables before localization, is the essential
known input.

\begin{maintheorem}[The formally smooth fibre locus]
\label{theorem-nonopen-formally-smooth-fibre-locus}
Let $p$ be a prime, let $k=\mathbf F_p$, and let $R=R_k$ be
the ring in \eqref{eq-cusp-construction}. Then $R$ is a
one-dimensional Noetherian domain and $k\to R$ is flat.
The set of primes $\mathfrak q$ such that $R_{\mathfrak q}$
is formally smooth over $k$ for its maximal-ideal topology is
exactly $\{(0)\}$. The locus of discrete formal smoothness is
the same set. This singleton is not open and contains no
nonempty open subset of $\Spec R$.
\end{maintheorem}

\begin{maintheorem}[The flat locus and the generic fibre]
\label{theorem-nonopen-frobenius-flat-locus}
For the same $R$, the absolute Frobenius map
\[
 F_R:R\longrightarrow R,\qquad a\longmapsto a^p,
\]
has flat locus exactly $\{(0)\}$ in the target spectrum.
In particular its flat locus contains no nonempty open subset.
If $A=F_R(R)\subset B=R$, then $A$ and $B$ are Noetherian
domains, $B\otimes_A\operatorname{Frac}(A)$ is a field,
and no nonempty open subset of $\Spec B$ is flat over $A$.
\end{maintheorem}

The last assertion addresses the domain formulation written in
brackets after question~4. It does not require a finite extension
of fraction fields. Both the literal unrestricted openness statement
and the proposed universal existence of a flat open in that domain
situation fail.

\subsection{Credit and the precise contribution}

Hochster's construction is the established source of the ring.
We use its algebraically closed form in
\citet[Theorem~3 and Remark~4, p.~1]{DattaMurayama2020},
which attributes the construction to Hochster's Propositions~1
and~2. Lemma~\ref{lemma-cusp-algebraic-scalar-descent} supplies
the short scalar-descent identification needed for the arbitrary
field in \eqref{eq-cusp-construction}. We make no claim that this
coefficient scope or the ring is new.

Kunz's theorem identifies the flatness of Frobenius with regularity
for Noetherian rings of positive characteristic
\citep[Tag~0EC0]{Stacks}. Thus Theorem~B is also a consequence
of the known regular locus of the Hochster ring. We give its
specific relation obstruction, which identifies the failure
without proving the general Kunz theorem. \citet{Murayama2025}
has explicitly applied Kunz's theorem to the flat-locus question,
using a two-dimensional local example credited to
Brodmann--Rotthaus and Nishimura. That local construction and
the present one-dimensional domain are different examples.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\linewidth}>{\raggedright\arraybackslash}p{0.32\linewidth}>{\raggedright\arraybackslash}p{0.35\linewidth}@{}}
\toprule
Question or input & Established source & Form used here\\
\midrule
Nonopen regular locus & Hochster, through Datta--Murayama, Theorem~3 &
The exact countable cusp ring and its coefficient descent\\
Local formal smoothness over a field & Stacks, Tag~07EL &
Comparison with geometric regularity; an explicit failed lifting test\\
Flat Frobenius & Kunz, through Stacks, Tag~0EC0 &
The relation $(z^p,-1)$ at every cusp\\
Openness with finite presentation & Stacks, Tags~00RC, 00TF, 038X &
The two separate positive repairs\\
\bottomrule
\end{tabular}
\end{center}

The paper's contribution is the precise application to the two
archival questions, the complete explicit local tests, and the
field-generic-fibre formulation. These are deductions and
clarifications of known constructions and criteria, without a
priority claim. The qualification about good rings is left at
its stated documentary scope; it does not specify a mathematical
class to which either counterexample could automatically be applied.

\section{Proof overview}

Each variable supplies a separate cusp factor before the
localization, and every nonempty open in the final spectrum meets
infinitely many singular points. Hochster's theorem supplies the global
Noetherian ring over an algebraically closed field. A determinant
norm shows that the displayed localization commutes with algebraic
extension of the coefficient field; faithful-flat descent then gives
the exact ring over any field.

At a closed point the local ring is a cusp
$L[z^2,z^3]_{(z^2,z^3)}$. The map $z^2\mapsto0$,
$z^3\mapsto\epsilon$ into $L[\epsilon]/(\epsilon^2)$
cannot lift to $L[\epsilon]/(\epsilon^3)$, since the cusp
equation would identify the nonzero element $\epsilon^2$ with
zero. Frobenius turns the generators $z^2,z^3$ into a pair
with a relation having a unit coefficient; flatness would force
every coefficient of such a relation into the maximal ideal.
At the generic point, in contrast, the relevant local rings
are fields. These local calculations determine both loci.

\section{The known cusp construction over an arbitrary field}

The algebraic extension in the following lemma need not be
separable. In particular, it applies to an algebraic closure
of an imperfect field.

\begin{lemma}[Scalar extension and the localization]
\label{lemma-cusp-algebraic-scalar-descent}
For every algebraic field extension $k'/k$, the natural map gives
\[
 R_k\otimes_k k'\simeq R_{k'}.
\]
\end{lemma}
\begin{proof}
The monomials with every exponent in $\{0,2,3,4,\ldots\}$
are a basis of $D_k$ over $k$. Thus $D_k\otimes_k k'=D_{k'}$,
and the ideals $P_{i,k}$ extend to $P_{i,k'}$. An element of
$S_k$ remains outside every one of these ideals, so there is
a natural map from the left-hand side to the right-hand side.

Take $f\in S_{k'}$. Its finitely many coefficients lie in
a finite extension $l/k$ inside $k'$. Multiplication by $f$
on the finite free $D_k$-module $D_l$ has a determinant
$N(f)\in D_k$. For each $i$, reducing its matrix modulo
$P_{i,k}$ gives multiplication by the nonzero element
$\bar f$ on
\[
 (D_k/P_{i,k})\otimes_k l
   =l[z_j^2,z_j^3\mid j\ne i].
\]
This ring is a domain. After inverting the nonzero elements
of $D_k/P_{i,k}$ it is a finite-dimensional domain over
$\operatorname{Frac}(D_k/P_{i,k})$, hence a field.
Multiplication by $\bar f$ is therefore invertible there.
Its determinant is the image of $N(f)$, so
$N(f)\notin P_{i,k}$. This holds for every $i$, giving
$N(f)\in S_k$.

The adjugate identity now inverts the multiplication matrix
after localizing at $S_k$. Applying the inverse to $1$ shows
that $f$ is a unit in $R_k\otimes_k l$, hence in
$R_k\otimes_k k'$. Every denominator of $R_{k'}$ is
already inverted on the left, proving the isomorphism.
\end{proof}

\begin{proposition}[Hochster's countable cusp ring]
\label{proposition-hochster-cusp-construction}
For every field $k$, the ring $R_k$ in
\eqref{eq-cusp-construction} is a one-dimensional Noetherian
domain. Its maximal ideals are exactly
$\mathfrak m_i=P_{i,k}R_k$, and
\[
 (R_k)_{\mathfrak m_i}
   \simeq L_i[z_i^2,z_i^3]_{(z_i^2,z_i^3)},\qquad
 L_i=\operatorname{Frac}\bigl(k[z_j^2,z_j^3\mid j\ne i]\bigr).
\]
Its regular locus is $\{(0)\}$. Every nonempty open subset
contains all but finitely many of its maximal ideals.
\end{proposition}
\begin{proof}[Verification from the known construction]
Let $K$ be an algebraic closure of $k$. Apply Hochster's theorem
in the form of \citet[Theorem~3 and Remark~4]{DattaMurayama2020}
to the local cusp $C=K[z^2,z^3]_{(z^2,z^3)}$ and the property
of being regular. This is a geometrically integral local domain
essentially of finite type, with residue field $K$. After any
field extension, the localization at the cusp ideal has dimension
one and two independent generators of its maximal ideal modulo
its square. Thus the extended algebra is not regular.
Every field is regular. These verify all the
hypotheses of the cited theorem.

The tensor product of its local factors is $U^{-1}D_K$,
where $U$ is generated by elements of the one-variable cusp
algebras $K[z_i^2,z_i^3]$ having nonzero constant term.
Each such polynomial lies outside
every $P_{i,K}$, so $U\subset S_K$. Further localization at
the common complement of the designated prime ideals gives
exactly $R_K$. The cited theorem therefore says that $R_K$
is Noetherian and that its maximal ideals are precisely
$P_{i,K}R_K$. This uses the known construction without
reproving its infinite tensor-product theorem.

By Lemma~\ref{lemma-cusp-algebraic-scalar-descent},
$R_K=R_k\otimes_k K$. The extension is faithfully flat,
so $R_k$ is Noetherian by \citet[Tag~033E]{Stacks}.
It is also integral, since $K/k$ is algebraic. Every maximal
ideal downstairs is the contraction of a maximal ideal
upstairs, and these contractions are exactly
$P_{i,k}R_k$, by faithful flatness. Thus the list of maximal
ideals is complete. They are distinct: $z_i^2$ belongs to
$P_{i,k}R_k$ and not to $P_{j,k}R_k$ when $j\ne i$.

Localizing $D_k$ at $P_{i,k}$ inverts every nonzero element
of the algebra in the other variables. It then inverts exactly
the polynomials in $z_i^2,z_i^3$ with nonzero constant
coefficient. This proves the displayed local identification.
The local cusp is one-dimensional, being finite integral over
$L_i[z_i^2]_{(z_i^2)}$. Its maximal ideal
has basis $z_i^2,z_i^3$ modulo its square, so its embedding
dimension is two. Hence every maximal localization is singular.
The domain $R_k$ has no further nonzero primes: such a prime,
inside a maximal ideal, would give a nonzero nonmaximal prime
in a one-dimensional local domain. Its zero localization is
a field. This proves the dimension and regular-locus assertions.

A nonzero numerator in $D_k$ involves only finitely many
variables and therefore belongs to only finitely many $P_{i,k}$.
Consequently every principal open defined by a nonzero element
of $R_k$ contains all but finitely many maximal ideals.
Every nonempty open contains such a principal open, proving
the final assertion.
\end{proof}

\section{The two explicit local obstructions}

\begin{lemma}[A cusp lifting test and a Frobenius relation]
\label{lemma-cusp-lifting-and-frobenius-obstructions}
Let $L/k$ be a field extension and
$T=L[z^2,z^3]_{(z^2,z^3)}$, with maximal ideal
$\mathfrak n=(z^2,z^3)$.
\begin{enumerate}[label=(\roman*)]
\item The continuous $k$-algebra map
\[
 T\longrightarrow L[\epsilon]/(\epsilon^2),\qquad
 z^2\longmapsto0,\quad z^3\longmapsto\epsilon,
\]
which is the identity on $L$, has no $k$-algebra lift to
$L[\epsilon]/(\epsilon^3)$. Thus neither maximal-adic nor
discrete formal smoothness holds.
\item If $\operatorname{char}L=p>0$, Frobenius $T\to T$
is not flat.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $x=z^2$ and $y=z^3$. Then
$T=(L[x,y]/(y^2-x^3))_{(x,y)}$. The map in (i) respects
the relation and sends every element outside $(x,y)$ to a
unit, so it is defined on the localization. It kills
$\mathfrak n^2$ and is continuous. The kernel of
$L[\epsilon]/(\epsilon^3)\to L[\epsilon]/(\epsilon^2)$
is square-zero. Any proposed lift has
\[
 x\longmapsto a\epsilon^2,\qquad
 y\longmapsto\epsilon+b\epsilon^2
\]
for $a,b\in L$, even if its restriction to $L$ is allowed
to vary. The square of the second image is $\epsilon^2$
and the cube of the first is zero. This contradicts
$y^2=x^3$, in every characteristic.

For (ii), let $N$ be the kernel of
$T^2\to T$, $(a,b)\mapsto ax+by$. Independence of $x,y$
in $\mathfrak n/\mathfrak n^2$ implies
$N\subset\mathfrak nT^2$. Flatness of Frobenius would
make the kernel of $(a,b)\mapsto ax^p+by^p$ the image of
$N\otimes_{T,F_T}T$. Every coordinate in that image belongs
to $F_T(\mathfrak n)T\subset\mathfrak n$.
But $z^p\in T$ for every prime $p$, because every integer
at least two belongs to the semigroup generated by two and
three. The relation
\[
 (z^p)x^p-y^p=0
\]
has coefficient vector $(z^p,-1)$, whose second coordinate
is a unit. This contradiction proves nonflatness, including
$p=2$ and $p=3$.
\end{proof}

\begin{proof}[Proof of Theorem A]
Proposition~\ref{proposition-hochster-cusp-construction}
gives the ring-theoretic assertions. The map $k\to R$
is flat because every vector space over a field is flat.
At the generic point the local ring is
\[
 \operatorname{Frac}(R)=k(z_1,z_2,\ldots),
\]
since $z_i=z_i^3/z_i^2$ belongs to the fraction field.
This is a separable field extension, and hence is formally
smooth with its discrete topology by the field criterion
\citep[Tag~0321]{Stacks}. The maximal ideal of this local
ring is zero, so its maximal-adic topology is discrete too.
Every other point is one of the maximal ideals in
Proposition~\ref{proposition-hochster-cusp-construction}.
Lemma~\ref{lemma-cusp-lifting-and-frobenius-obstructions}(i)
excludes both kinds of formal smoothness there. Finally,
every nonempty open meets the infinite family of maximal
ideals, proving both nonopenness assertions.
\end{proof}

\begin{proof}[Proof of Theorem B]
For every prime $\mathfrak q$ of $R$,
$F_R^{-1}(\mathfrak q)=\mathfrak q$, since
$a^p\in\mathfrak q$ if and only if $a\in\mathfrak q$.
At the generic point the induced map is a map of fields,
so it is flat. At a maximal point the induced local map
is precisely Frobenius on its local cusp ring, which is
not flat by Lemma~\ref{lemma-cusp-lifting-and-frobenius-obstructions}(ii).
This determines the locus; its topological properties follow
from Proposition~\ref{proposition-hochster-cusp-construction}.

Since $R$ is a domain, Frobenius identifies $R$ with its
image $A$, so $A$ is a Noetherian domain. In the generic
fibre of $A\subset B=R$, every nonzero $r^p\in A$ is
inverted. Every nonzero $r\in R$ is therefore inverted,
because
\[
 r^{-1}=r^{p-1}/r^p.
\]
Thus $B\otimes_A\operatorname{Frac}(A)=\operatorname{Frac}(R)$.
The inclusion $A\subset B$, after identifying its source
with $R$, is the Frobenius map just considered. Its flat
locus has no nonempty open subset, as asserted.
\end{proof}

\section{Localization and the finite-presentation boundary}

The following separates generalization stability from openness
in the manuscript's discussion. A generalization of a prime
$\mathfrak q$ is a prime $\mathfrak q'\subset\mathfrak q$.

\begin{proposition}[Generalization stability]
\label{proposition-flat-and-field-smooth-generization}
For any ring map $A\to B$, the flat locus in $\Spec B$
is stable under generalization. For a Noetherian algebra
$B$ over a field $k$, the locus where $B_{\mathfrak q}$
is formally smooth over $k$ in its maximal-ideal topology
is also stable under generalization.
\end{proposition}

The first statement is the localization property of flatness,
Tag~00HT. For the second, Tag~07EL identifies the condition
with geometric regularity over $k$ (with regularity alone
in characteristic zero). Finite field extensions commute
with localization, and a localization of a regular ring
is regular, Tags~0382 and~0AFS \citep{Stacks}. These are
the established localization criteria. In the example both
loci are the singleton consisting of the generic point;
it is stable under generalization without being open.
This field-base assertion does not by itself settle every
relative localization question suggested by the notes.

\begin{proposition}[The known finite-presentation repairs]
\label{proposition-finite-presentation-openness-repairs}
Let $A\to B$ be a ring map of finite presentation.
Its flat locus in $\Spec B$ is open. If in addition $B$
is flat over $A$, then the locus of geometrically regular
fibre points is the smooth locus and is open. Equivalently,
the locus of maximal-adically formally smooth local fibre
rings is open.
\end{proposition}

For $\mathfrak p=\mathfrak q\cap A$, the local fibre ring is
$B_{\mathfrak q}/\mathfrak pB_{\mathfrak q}$. It is Noetherian
because the fibre is of finite type over the residue field
$\kappa(\mathfrak p)$, even if $A$ and $B$ are not Noetherian.
The first assertion is Tag~00RC with the finitely presented
$B$-module $B$. For the second, geometric regularity of a
point on a finite-type scheme over a field is equivalent
to smoothness there, Tag~038X; the local flatness and
smooth-fibre criterion is Tag~00TF. The local-field
formal-smoothness formulation is Tag~07EL
\citep{Stacks}. These cited theorems give the assertions
with their exact hypotheses. No new proof of these general
openness theorems is needed here.

\subsection{Scope of the negative answers}

The field-base morphism in Theorem~A and the Frobenius
morphism in Theorem~B satisfy the stated Noetherian
hypotheses. Neither is asserted to be of finite presentation;
indeed the respective openness theorem would contradict
the locus computed above if that additional condition held.
Their common ring has infinitely many closed singular points,
although each nonzero element belongs to only finitely
many of the corresponding maximal ideals. This is why
checking each local ring separately does not supply an
open neighbourhood of the generic point.

The source's phrase about good rings is not a definition
of a modern class such as excellent rings or finite-type
algebras. The proved negative statements concern the
unrestricted questions, and the positive statements concern
the explicit finite-presentation hypotheses above.
The ambiguous reference beside the localization question
and the proposed resolution route are not assigned stronger
mathematical content. The broader question comparing
ordinary and maximal-adic formal smoothness in scan~020
is distinct from the two loci considered here.

\section*{Method and records}

This paper is AI-produced by GPT-6 Astra (OpenAI), ChatGPT
Pro mode, on 29 November 2026. Its sources are credited at the
precise statements used, and its explicit deductions are
proved in the text. The two main theorems were independently
reconstructed from their statements by a separate instance of
the same model, without consulting these proofs or mathematical
sources before completing that reconstruction. The entire paper
also received separate mathematical and explanatory readings,
followed by checks of the resulting revisions. These are
same-model checks, without formal verification.
Supporting records are available through
\url{\workbenchurl}; the permanent record address is
\url{\recordurl}. Our text is dedicated to the public domain
under CC0 1.0. The cited authors retain their own rights.
Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max read every proof and every page.
No human has checked the paper.

\end{document}